\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Finding short proofs with clause exchange}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Finding Short Proofs with Clause Exchange across Finite Fields},
  pdfkeywords={proof complexity, polynomial calculus, automatability, pigeonhole principle, clause exchange}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem*{remark*}{Remark}

\newcommand{\F}{\mathbb F}
\newcommand{\hl}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\setlist{itemsep=2pt,topsep=4pt}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.1em}
\allowdisplaybreaks[2]
\newcommand{\bits}{\{0,1\}}
\newcommand{\PCR}{\mathsf{PCR}}
\newcommand{\PC}{\mathsf{PC}}
\newcommand{\NP}{\mathsf{NP}}
\newcommand{\PT}{\mathsf{P}}
\newcommand{\ddic}{\mathfrak d}
\newcommand{\Match}{\mathsf{Match}}
\newcommand{\red}{\operatorname{red}}
\newcommand{\Sc}{\mathcal S}
\newcommand{\cnf}{\mathcal H}
\newcommand{\lift}{\mathcal J}
\begin{document}
\title{Finding Short Proofs with Clause Exchange\\[2pt] across Finite Fields}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\vspace{-2em}
\begin{abstract}
A dictionary lists literal monomials on which a linear-algebra
test can certify a contradiction. How hard is it to find the list?
Fix a nonempty finite set of finite fields. A prover may use
polynomial calculus with twin variables over any of these fields
and pass certified clauses between them. On contradictory inputs,
finding a successful dictionary in time polynomial in the input
length and the minimum dictionary size is possible deterministically
if and only if $\PT=\NP$. The same barrier holds for listing candidates
that contain a successful sublist whenever the budget suffices.
For each fixed $0<\varepsilon<1$ our reduction always outputs a
contradiction of length $N$, with clause width and variable
occurrence both at most three. Satisfiable sources give short
resolution proofs. Unsatisfiable sources require dictionaries of
size $2^{\Omega(N^{1-\varepsilon})}$ even with unrestricted clause
exchange. A common test for exported clauses keeps the degree bound
independent of the number of exchanges.
\end{abstract}

\section{The cost of choosing monomials}\label{sec:intro}

A prover working over several fields can certify a clause in one
field and use it in another. A \emph{word} is a literal monomial
specifying a partial assignment. Given a \emph{dictionary} of such
words, we can test for contradiction in polynomial time~\cite{LiD}.
Among the $3^v$ words on $v$ bits, can we find a small dictionary
efficiently when one exists?

Fix a nonempty finite set $\Sc$ of finite fields. Let $\ddic(F)$
denote the minimum cardinality of a detecting dictionary with
unrestricted exchange, as defined in Section~\ref{sec:model}.
The length $N$ counts variables, clauses and literal occurrences.
Width means maximum clause length, and occurrences count both signs
together. The primal graph joins distinct variables in a common clause.

\begin{theorem}[Gap with unrestricted exchange]\label{thm:gap}
For every fixed $0<\varepsilon<1$ there is a deterministic
polynomial-time map from $3$-CNFs $A$ to unsatisfiable CNFs
$\lift(A)$ of length $N$. Each clause has two or three literals,
each variable occurs at most three times and the primal graph has
maximum degree at most four. The map is independent of $\Sc$.
\begin{enumerate}
\item If $A$ is satisfiable, $\lift(A)$ has a polynomial-size
resolution refutation and a polynomial-size detecting dictionary
in any single field, without exchange.
\item If $A$ is unsatisfiable, then
$\ddic(\lift(A))\ge 2^{\Omega(N^{1-\varepsilon})}$. The same lower
bound holds for the size of proofs with clause exchange, even if
they can also branch on input bits.
\end{enumerate}
\end{theorem}

The reduction depends on $\varepsilon$. This does not yield
a linear exponent for a single reduction. Binary variable names
increase the length by at most a logarithmic factor, which can
be absorbed by first using a smaller $\varepsilon$. The local graph
in Section~\ref{sec:graph} can be very large even though its size
is constant. The reduction is intended for asymptotic bounds.

Call a search \emph{competitive} if, on each contradictory input,
it produces a detecting dictionary in time polynomial in
$2+N+\ddic(F)$. Its output need not be optimal. No termination
condition is imposed on satisfiable inputs. Define competitive
proof search in the same way using minimum proof size.

\begin{theorem}[Search and candidate lists]\label{thm:search}
Deciding $\ddic(F)\le t$ for unary $t$ is $\NP$-complete.
The reductions give contradictory formulas in both cases.
The following statements are equivalent.
\begin{enumerate}
\item $\PT=\NP$.
\item There is a deterministic competitive dictionary search.
\item Given $F,t$, a deterministic algorithm in time polynomial in
$N+t$ outputs an explicit list of words. Whenever $\ddic(F)\le t$,
the list contains a detecting dictionary as a subset.
\item For some constant $\alpha>0$, a deterministic algorithm
outputs a detecting dictionary in polynomial time in $N$ whenever
$\ddic(F)\le N^\alpha$. Its output may exceed this threshold.
\item There is a deterministic competitive search for flat proofs.
\item There is a deterministic competitive search for hybrid proofs
with queries and clause exchange.
\end{enumerate}
All these conclusions hold even for formulas with only binary and
ternary clauses, at most three occurrences per bit and primal
maximum degree at most four.
The decision result and items (i)--(iv) hold with any fixed public
width cap or prescribed schedule, or both, using the corresponding
minimum and a nonempty terminal set.
\end{theorem}

In (iii) the algorithm must write out its list, which may have more
than $t$ entries. It has
no obligation to identify the successful sublist. In (iv) a polynomial time bound is
required only on promised inputs. Outside the promise the algorithm
may even run forever.
At width at most two, or at most two occurrences per variable,
one can construct a polynomial-size dictionary in polynomial time on
every contradictory input (Proposition~\ref{prop:easy}).

\subsection{Which part of the search is hard?}

\hl{A given list}
Hakoniemi~\cite[Sections~3.1 and~3.3]{Hak} gives a search
algorithm for polynomial calculus over a finite field with a
prescribed set of monomials. The dictionary test of Li~\cite{LiD}
uses a reduced algebra with opposite symbols for each bit.
It allows whole words as multipliers and includes a rule for passing
clauses. We ask how hard it is to supply the words on which this
test succeeds. A dictionary bounds the support of the reduced
calculation. Intermediate lines in a formal proof reconstructed
from it can use other monomials.

\hl{A choice of fields}
Atserias and M\"uller~\cite[Theorem~2]{AM} proved hardness of
automating resolution, with a quantitative gap in refutation size.
De Rezende, G\"o\"os, Nordstr\"om, Pitassi, Robere and Sokolov
\cite[Theorem~1.1]{DGR} obtained a common reduction for resolution,
Nullstellensatz and polynomial calculus, allowing twin variables
in the lower bound. We use the revised version. For
Sherali--Adams see the separate work of Acheampong, Davis and
Robere~\cite{ADR}.

A lower bound valid separately over every field still leaves a
problem. The first public clause changes the axioms available for
the next calculation. Two fields may have short joint proofs on a
family where both are individually hard~\cite{LiC}. Earlier work
also compares fixed orders of exchange~\cite{LiO} and bounds joint
degree and width in terms of proof size~\cite{LiW}. Our search
problem allows arbitrary changes of field. Proposition~\ref{prop:block}
associates a single query tree to a whole word. It characterizes
the low-degree derivability of the translated word by a condition
independent of the field. Each receiving field can therefore derive
that word afresh at the same degree.

\Needspace{5\baselineskip}
\hl{The quantitative loss}
We use the layered construction, repeated matching, backward
queries and block selectors of de Rezende et al.~\cite[Sections~5, 6 and~10]{DGR}.
Here each slot has a constant bound on the number of possible
predecessors and successors. This permits a backward search using only row queries.
We make every clause between blocks binary before adding selectors.
A projection then handles both signs of each new splitting variable,
so it also applies to lists chosen after the transformation. This
gives a bound on the list size directly in terms of the number of
blocks tested by one word. Section~\ref{sec:lift} compares it with
the estimate obtained by using the general width theorem.

Section~\ref{sec:model} gives the dictionary test and its proof
interpretation. Sections~\ref{sec:graph} and~\ref{sec:obstruction}
develop the common obstruction. The formula and its projection
are in Sections~\ref{sec:prefix} and~\ref{sec:lift}.
Section~\ref{sec:search} derives the search results.
\section{Proofs and the dictionary test}\label{sec:model}

We recall the sparse criterion of Li~\cite{LiD}.
We give a direct count for passing from a hybrid proof to a dictionary. All certificates use only
the bits of the written input. The extra bits in the reduction will
be part of that input.

\subsection{Certificates}

Polynomial calculus with resolution ($\PCR$) uses two formal symbols
$x_i,\bar x_i$ per bit. A line $f$ asserts $f=0$. Initial lines are
\[
 x_i^2-x_i,\quad \bar x_i^2-\bar x_i,\quad x_i+\bar x_i-1,\quad
 P_C=\prod_{\ell\in C}z_\ell ,
\]
where $C$ ranges over the available clauses and $z_\ell$ denotes the
symbol of the opposite literal. Thus $P_C$ indicates falsity of
$C$ on Boolean assignments. Clauses are sets of literals. Discard
tautologies. The rules are linear combination of two lines over the
chosen field and multiplication of one line by a single symbol.
The lines of a refutation end in $1$.

To publish $C$, refute the available clauses together with the
units falsifying $C$. In a flat proof each certificate uses the
input and earlier publications. The last target is the empty clause,
which needs no temporary units. A hybrid proof is a binary tree,
where each node may publish a list before querying a bit or finishing
with a refutation. Each query has two children, inheriting
opposite units. The input remains available as written. At a node
a prover can also use the path units and all earlier publications
along this path. Internal lines stay private. Size is the sum of the
numbers of nodes, target clauses, literals in these clauses,
written lines (including used premises) and monomial occurrences
in the expanded lines. The written input itself is charged to $N$.
We can charge every factor of every monomial as well. Indeed,
formal degree grows by at most one per multiplication beyond
the maximum axiom degree, so these conventions differ by at most
a polynomial including $N$. Coefficients have constant cost.

For flat proofs, a schedule $(A_1,\ldots,A_s;A_*)$ specifies allowed subsets of
$\Sc$ for the successive batches and a nonempty set $A_*$ for
the final refutation. A batch can be empty. A certificate in a batch
can use publications only from strictly earlier batches.
The cap $B\in\{0,1,\ldots\}\cup\{\infty\}$ bounds the width of
published clauses. The empty clause can be published even for
$B=0$, and the terminal field can then cite it. We impose no cap
on the input or private lines.

\subsection{Words and detection}

A \emph{word} records a partial assignment as a product of formal
symbols, using $x_i$ for value one and $\bar x_i$ for zero. The empty
word is $1$. Publishing $x\bar y$ asserts
$x\bar y=0$, or equivalently the clause $\neg x\vee y$. Use the algebra
\[
 R_K=K[x_i,\bar x_i:1\le i\le v]/
 (x_i^2-x_i,\bar x_i^2-\bar x_i,x_i\bar x_i:1\le i\le v).
\]
Products are consistent unions, with conflicts sent to zero. The
words form a basis, by evaluating $1,x_i,\bar x_i$ on
$(0,0),(1,0),(0,1)$ and tensoring. The complement equation is
a separate generator. Write $\red$ for reduction in $R_K$.
This distinction lets a long product of twins
remain a single word.

A dictionary $D$ is a set of words containing $1$. It need not
contain divisors of its words. Write $V_K=\operatorname{span}_K D$.
Given earlier publications $P\subseteq D$, start with their words,
each input $P_C\in D$, and each complement equation for which
both singleton words are in $D$. Take the least subspace $U_K$
of $V_K$ containing these generators and satisfying
\begin{equation}\label{eq:closure}
 f\in U_K,\quad h\in D\cup\{x_i,\bar x_i:1\le i\le v\},\quad
 hf\in V_K\quad\Longrightarrow\quad hf\in U_K.
\end{equation}

\hl{Two calculations}
The clauses $x\vee y$ and $x\vee\neg y$ give $\bar x\bar y=0$
and $\bar x y=0$. Their sum minus $\bar x(y+\bar y-1)$ gives
$\bar x=0$. The six words $1,\bar x,y,\bar y,\bar x y,\bar x\bar y$
suffice for this inference. A second field can use the unit clause
$x$ once it has been published.

The support test in \eqref{eq:closure} applies after cancellation.
For example, with $D=\{1,x,xy,yz\}$ and $h=yz$ one has
$\red(h(x-xy+1))=yz$. The two contributions to $xyz\notin D$
cancel. This illustrates the support test for a prospective product,
without assuming the given polynomial has been derived.

\hl{Detection}
At each batch, publish every word of $D$ of length at most $B$
belonging to some permitted sender's current space. Keep earlier
publications. Detection means that after the last batch some
terminal field has $1$ in its space. For unrestricted exchange
use all fields in each batch and at the terminal step, and stop
when the public set stabilizes. The minimum cardinality is infinity
if no dictionary detects.

For example, on the fixed dictionary
of $419$ words in~\cite[Theorem~6.1]{LiD}, neither $\F_2$ nor $\F_3$
detects alone. The former derives $p=0$ and the latter $\bar p=0$.
Either unit sent to the other field suffices. This example concerns
a particular dictionary, independently of whether it is optimal.

\begin{lemma}[Sparse criterion, cf.~\cite{LiD}]\label{lem:criterion}
Detection is monotone under enlarging $D$ and is decidable in
polynomial time in $N+|D|$ for fixed communication rules.
A flat proof of size $s'$ gives a detecting dictionary of size at most
$1+2s'$. A detecting dictionary of size $M$ gives a flat proof
of size polynomial in $N+M$. Both conversions preserve schedules
and caps. With unrestricted exchange a hybrid proof of size $s'$
gives a detecting dictionary of size at most $2s'$.
\end{lemma}
\begin{proof}
\hl{Testing} Put $M=|D|$. Enlarging $D$ preserves every legal step. For each
$h$ form its multiplication matrix on $D$, with one row per
distinct nonzero product and with the dictionary rows distinguished.
On a basis of the current space compute the kernel of the outside
rows. Adjoin the images of this kernel on the inside rows.
This is exactly \eqref{eq:closure}. There are at most $M$ strict
dimension increases per saturation and at most $M$ strict increases
of the public set. Word membership is a linear system.

\hl{From a flat proof} For a certificate of $C$ let $g=P_C$. Retain the nonzero reductions
of $u$ and $gu$ for every monomial occurrence $u$ in the certificate,
taking the union over all certificates and adding $1$. The final
line of each certificate ensures $g\in D$. In its field derive the
reduced image of each line multiplied by $g$. Multiplication by $g$
is permitted on retained input, complement and earlier public
premises. Temporary units vanish under $g$, as do the Boolean
axioms. The two rules preserve the claim by linearity and
\eqref{eq:closure}. The conclusion gives $g$ for publication,
and at the terminal step gives $1$.

\hl{From a detecting dictionary} Record a basis during each saturation. Each insertion
uses a generator or a product of a linear combination of at most
$M$ previous vectors. Form it in formal $\PCR$ by successive
symbol multiplications. Remove repeated factors by idempotence and
conflicts by $x_i\bar x_i=0$, obtained by subtracting $x_i^2-x_i$
from $x_i(x_i+\bar x_i-1)$. Multiply these identities by the
surrounding monomial as needed. The unnormalized product has at
most $M$ terms of degree at most $2v+1$. Thus normalization and
the cancellation of outside terms use only polynomially many
written symbols and steps. For a published word
$g=a_1\cdots a_r$ derive $g=0$. The units falsifying its clause
set the opposite symbols to zero. Complements give $a_j-1=0$, so
\[
        g-1=\sum_{j=1}^{r}\Bigl(\prod_{i<j}a_i\Bigr)(a_j-1)=0.
\]
Subtract to refute. If $r=0$, the word itself is a refutation.
Replay the basis separately for each first publication and the
terminal step, using only earlier batches. This takes at most
$M+1$ replays.

\hl{From a hybrid proof}
Let $e_\rho$ be the word recording the answers on a consistent
root-to-node path $\rho$, with $e_\varnothing=1$. Keep publications
made before a repeated query and then follow its known answer.
For a certificate of $C$ at this node, including $C=\emptyset$
at termination, put $g=\red(e_\rho P_C)$. If $g=0$ the path already
satisfies the clause. Otherwise keep the nonzero reductions of $u$
and $gu$ as in the flat case, and publish the word $g$. This
excludes the simultaneous occurrence of the path and the falsity
of $C$.

To justify the step, multiply the certificate by $g$ as above. Path
units and temporary units vanish. For an earlier clause $B$ on a
prefix $\tau$ of $\rho$ we have
\[
           \red(g e_\tau P_B)=\red(gP_B).
\]
Thus its guarded publication suffices. If that publication was
omitted because its image was zero, the required product is zero
as well. In particular, when a premise is an input clause, the
flat calculation applies to its original mask. The same argument covers $\tau=\rho$ for earlier
certificates at the current node.

Include all path words and both symbols of every queried bit.
A leaf supplies $e_\rho$. At the first query of $x$ on this path, the two children
supply $e_\rho x$ and $e_\rho\bar x$. Subtract
$e_\rho(x+\bar x-1)$ from their sum and publish $e_\rho$.
A repeated query needs just the consistent child's word. Process
the local certificates on entry and these exclusions on return.
The root gives $1$. Unrestricted exchange allows this order and
the widths of the guarded clauses.

The original tree has $V=2I+1$ nodes for $I$ queries. If $T$ counts
monomial occurrences, the total number of words is at most
\[
            1+2T+V+2I=2(T+V)\le 2s'.
\]
Here $s'$ includes the charge for every tree node.
\end{proof}

We allow weakening in resolution. Its simulation in any
field is direct. For a resolvent mask $u$ on pivot $x$, multiply
the parental masks by the missing factors to get $ux,u\bar x$.
Subtract $u(x+\bar x-1)$ from their sum. Weakening just adds factors.
In particular every contradictory
CNF has a detecting dictionary, by completeness of resolution.
Conversely, a model of the input would satisfy each published
clause by induction and rule out a final refutation.
\section{Sparse matching instances at prescribed sizes}\label{sec:graph}

We need a graph with $2m$ rows and $m$ columns for which small
row sets have many private neighbors. Both degrees must be bounded.
The precise size matters because we need a deterministic reduction
at every sufficiently large input length.

\subsection{The graph}

For a row set $U$, let $\partial U$ be the columns adjacent to
exactly one row of $U$. We use the edge and vertex construction
of Alon and Capalbo~\cite[Section~4]{AC}, with a fixed local graph
as in lossless expander constructions~\cite{Gol}. We give the
parameters for the required ratio and sizes.

\begin{lemma}\label{lem:graph}
There are constants $C_0,\Delta\in\mathbb N$ and $\gamma>0$
such that for $m=C_0 B_0^2$, for every sufficiently large integer $B_0$,
one can construct in deterministic polynomial time in $B_0$ a simple
bipartite graph $G$ with $2m$ rows and $m$ columns, both degrees at
most $\Delta$, such that, for $R=\lfloor\gamma m\rfloor$,
\begin{equation}\label{eq:boundary}
       |\partial U|\ge 2|U| \qquad (1\le |U|\le R).
\end{equation}
\end{lemma}
\begin{proof}
\hl{A fixed local graph}
Choose a sufficiently small rational $\delta>0$.
For every sufficiently large multiple $d$ of four there is a graph
from $d$ ports to $d/4$ places, of left degree at most eight,
in which each set of $a\le\delta d$ ports has at least $4a$
unique neighbors. Choose eight places per port independently with
replacement. The probability that some $a$ ports have at most
$6a$ neighbors is bounded by
\[
 \binom da\binom{d/4}{6a}(24a/d)^{8a}
 \ \le\ (e^7\,24^2 a/d)^a .
\]
Take $\delta$ with $24\delta<1$ and $e^7\,24^2\delta<1/4$.
The sum for $a\ge1$ in this range is less than one. After merging
parallel edges, more than $6a$ neighbors and at most $8a$ incidences
give at least $4a$ unique neighbors.

\hl{A regular graph of incidences}
Put $b=B_0^2$. On $(\mathbb Z/B_0\mathbb Z)^2$ take the eight
permutations consisting of
\[
 (x,y)\mapsto(x+2y+i,y),\qquad
 (x,y)\mapsto(x,y+2x+i),\qquad i\in\bits ,
\]
and their inverses. The adjacency matrix $A_0$, counting all
multiplicities, has second largest eigenvalue at most $5\sqrt2$
by the Margulis--Gabber--Galil bound~\cite[Theorem~8.2]{HLW}.
The lazy matrix $P=(8I+A_0)/16$ is positive semidefinite.
Choose a fixed power $r$ so that $d=16^r$ is large enough above
and $\lambda=((8+5\sqrt2)/16)^r\le\delta/4$.
For example, $\delta=10^{-8}$ and $r=512$ suffice, since $e<3$
and $5\sqrt2<7.1$. Use $dP^r$ as the biadjacency matrix of a bipartite multigraph
with $b$ vertices per side. Its entries are integers and all
degrees are $d$. Each copy of an edge has a distinct port at each
endpoint. For sets $X,Y$ on opposite sides, the number of edges
between them satisfies
\begin{equation}\label{eq:mix}
 e(X,Y)\le d|X||Y|/b+\lambda d\sqrt{|X||Y|}.
\end{equation}
Indeed, separate the constant parts of the indicator vectors and
apply the norm bound on their orthogonal complements.

\hl{The final graph}
Each of the $db$ edges becomes a row. At each vertex attach the
fixed local graph to its ports, using a private set of $d/4$
columns. Join each row to the places of its two ports.
There are $db/2=m$ columns. We may attach any unused places at a vertex
to distinct ports at that vertex. This only adds columns that
previously had no neighbors, so no boundary decreases.
The row degree is at most eighteen
and the column degree at most $d$. The exhaustive search for the
local graph depends only on constants, so it can be performed once
and the resulting graph fixed in the algorithm.

Select $s$ rows, with $s\le\delta^2 db/4$. Call a vertex heavy
if more than $\delta d$ selected edges meet it. Each side has
at most $s/(\delta d)$ heavy vertices. By \eqref{eq:mix} the
number of edges with both endpoints heavy is at most
\[
             \frac{s^2}{\delta^2 db}+\frac{\lambda s}{\delta}
             \le s/2.
\]
There are at least $s/2$ selected ports at light vertices. Each
light vertex contributes at least four times its number of selected
ports to the boundary. Its columns are private to that vertex,
so these contributions are disjoint. This proves
\eqref{eq:boundary} with $C_0=d/2$, $\Delta=d$ and $\gamma=\delta^2/2$.
\end{proof}

\subsection{Prescribing a small matching}

For a graph $G$ of Lemma~\ref{lem:graph} use variables $X_{ij}$
on edges. In ordinary polynomial calculus $\PC$, with the same
rules as $\PCR$ but no twins, take the equations $\Match(G)$
\begin{equation}\label{eq:match}
 \sum_{j\in N(i)}X_{ij}=1,\qquad X_{ij}^2=X_{ij},\qquad
 X_{ij}X_{ij'}=0,\qquad X_{ij}X_{i'j}=0
\end{equation}
for distinct alternatives in the last two equations. There is no
column-sum equation. Degree is the maximum formal degree of a line.

We will apply the following result of Mik\v{s}a and
Nordstr\"om~\cite[Theorem~5.8]{MN}. If a graph of left degree at
most $\Delta$ has $|\partial U|\ge |U|$ through size $s$, then
the graph functional pigeonhole formula requires $\PC$ degree
strictly greater than $s/(2\Delta)$ over any field.

\hl{Conventions in the degree bound}
Mik\v{s}a and Nordstr\"om~\cite{MN} use zero for true. Substitute
$X_{ij}=1-x_{ij}$ in any proposed proof of \eqref{eq:match}.
A multiplication by $X_{ij}$ is simulated on a translated line
$f$ by deriving $x_{ij}f$ and then $f-x_{ij}f$. This costs at
most the degree of the original multiplication step. The Boolean
axiom is invariant, and the conflicts translate to the corresponding
clause equations. Multilinearizing the translated lines if needed
does not increase degree.

In our notation the row clause gives $\prod_j(1-X_{ij})=0$.
Every term of degree at least two contains a row conflict. Subtract
the corresponding monomial multiples and change sign to get
$\sum_j X_{ij}-1=0$ in degree at most $\Delta$. Translating this
derivation supplies each missing premise. Thus a refutation of
\eqref{eq:match} in degree $D'$ would give a refutation of the
clause system in degree at most $\max\{D',\Delta\}$. We apply
the result only when $s/(2\Delta)\ge\Delta$.

A pin on $T$ assigns one neighbor to each row of $T$.
Following the extendible matching argument of Atserias, M\"uller
and Oliva~\cite{AMO}, call it \emph{extendible} if it is injective
and every request of at most $R$ further rows admits a matching
respecting the pin. The matching may depend on the request.
The empty pin is extendible by Hall's theorem and \eqref{eq:boundary}.

\begin{lemma}[Two outcomes for a pin]\label{lem:pin}
Let $a=|T|\le\lfloor R/2\rfloor$ and write $e_T$ for the product
of the chosen variables. For sufficiently large $m$ the following
hold in every field.
\begin{enumerate}
\item If the pin is not extendible, $e_T=0$ is derivable in
$\Match(G)$ in degree at most $2a+2$.
\item If it is extendible, fixing the pinned rows to their chosen
values leaves a system requiring refutation degree greater than
$\lfloor R/2\rfloor/(2\Delta)$.
\end{enumerate}
\end{lemma}
\begin{proof}
A collision proves (i) immediately. Otherwise let $Y$ be the occupied
columns. By Hall's theorem a failed request contains a set $U$
of at most $R$ rows with $|N(U)\setminus Y|<|U|$.
Since $|N(U)|\ge2|U|$, we have $|U|<a$.
Use the row sums to expand $e_T$ successively over all choices
for $U$. Every term has a conflict with the pin or within $U$.
The degree needed is at most $a+|U|+2$.

For (ii) we give the boundary closure argument
of Berkholz and Nordstr\"om~\cite[Lemma~4.4]{BN} with the pin
kept fixed. Start with $L=\varnothing$. On the rows outside
$T\cup L$ and columns outside $Y\cup N(L)$, if some nonempty
set of size at most $\lfloor R/2\rfloor$ has fewer unique
neighbors than its size, add this set to $L$.
Inductively $|L|\le |Y|$. Indeed the enlarged set has size at
most $R$ before applying this bound again. Any column unique to
the enlarged $L$ in the initial graph either belongs to $Y$
or was a unique neighbor of the batch containing its only row
when that batch was added. Hence
\[
                 2|L|\le|\partial L|\le |Y|+|L|.
\]
At termination $|L|\le a\le R$, so extendibility allows us to
match $L$ respecting the pin. Make a further restriction by fixing these additional rows
and setting to zero every remaining variable for an occupied column. Relative to the graph at termination this restores whole
columns of $N(L)\setminus Y$ left unused. This cannot decrease
a boundary. We have removed $a+|L|$ rows and exactly as many
columns. The remaining rows outnumber the columns by $m$.
Under this further restriction the axioms are zero or axioms of
the residual graph. Apply the degree theorem with
$s=\lfloor R/2\rfloor$. A low-degree refutation after fixing
$T$ alone would restrict to one on this graph.
\end{proof}
\section{A common test for clauses in different fields}\label{sec:obstruction}

A row query asks a row $i$ for its choice $j\in N(i)$.
A full answer table gives independent choices to all rows and
may contain collisions. A deterministic query tree is defined on
all such tables. We can bypass a repeated query using the known
answer. Its leaves then specify pins, one per path. For a tree $T$
with scalar outputs put
\[
                 [T]=\sum_{\pi} c_\pi e_\pi ,
\]
where $c_\pi$ is the output and $e_\pi$ is the product of edge
variables on the path. Include all leaves, including those with
collisions. A depth-$a$ tree gives a polynomial of degree at most $a$.
A Boolean tree accepts a path when its output is one.

\begin{lemma}[Comparing computations]\label{lem:compare}
Two trees of depths $a,b$ computing the same function on full answer
tables have provably equal polynomials in degree at most $a+b+2$.
If trees of depths $a,b$ are run successively and their outputs
multiplied, the product of their polynomials equals the polynomial
of the combined tree within the same degree bound.
\end{lemma}
\begin{proof}
The sum of the path weights of a tree equals one by expanding
the row sums from the root down. For the comparison, multiply each
output sum by the other's sum of weights. On a pair of paths that
agree on every common row the coefficients agree, since their
union extends to a full answer table. For any disagreement the
product contains a row conflict. For the product assertion,
concatenate the trees. Drop inconsistent repeated answers by the
same conflict equations and remove repeated equal factors by
idempotence. All corrections are monomial multiples of axioms
within the degree bound. A polynomial multiple of a derived line
can be formed term by term by multiplying the last line, without
multiplying its derivation.
\end{proof}

Partition the input bits of a formula $H$ into blocks. Suppose that
each block is computed by a fixed row-query tree of depth at most
$q$. These trees jointly give a Boolean assignment on every full
answer table. We require the following local property.
For each input clause, run the trees for its blocks, remembering
previous answers. On any fixed table the union of rows queried
and their answers is independent of block order, since each tree
uses cached answers exactly as it would use fresh ones. No path whose pin is extendible falsifies the
clause. We call the number of blocks touched by a word its
\emph{block width}. A word may read every bit of any one block.

\begin{proposition}[Repeated changes of field]\label{prop:block}
Suppose $q,w\ge1$ and
\begin{equation}\label{eq:budget}
            4qw+2\le \frac{\lfloor R/2\rfloor}{2\Delta}.
\end{equation}
Under the local property above, for sufficiently large $m$
no dictionary of block width at most $w$ detects $H$, even with unrestricted exchange. Here the block
width of a dictionary is the maximum over its words.
\end{proposition}
\begin{proof}
For each word $u$ of block width at most $2w$ run the trees of
its blocks in a fixed order and test the word on their outputs.
Write $L(u)$ for the polynomial of this Boolean tree, with
$L(1)=1$ and $L(0)=0$. Use the same trees in every field, extending
$L$ linearly over the field at hand. The values $L(u)$ are defined
also for words absent from the dictionary.

\hl{What can be transferred}
For a word $u$ of block width at most $w$ we claim the equivalence
\begin{equation}\label{eq:transfer}
\begin{aligned}
 &L(u)=0\text{ is derivable in degree at most }4qw+2\\
 &\hspace{20mm}\Longleftrightarrow\
 \text{no accepting path for $u$ has an extendible pin}.
\end{aligned}
\end{equation}
The bound in \eqref{eq:budget} implies $qw\le\lfloor R/2\rfloor$.
If no accepting path is extendible, apply Lemma~\ref{lem:pin}(i)
to each accepting path of length at most $qw$ and add the derivations.
This costs degree at most $2qw+2$. Conversely,
fix the rows of an extendible accepting path. Its weight becomes one
and every other weight becomes zero at the first different answer.
A derivation of $L(u)=0$ would become a low-degree refutation,
contradicting Lemma~\ref{lem:pin}(ii) and \eqref{eq:budget}.
The right side of \eqref{eq:transfer} makes no reference to a field.

\hl{What stays inside one field}
For each $f$ admitted into a native space $U_K$ we prove that
$L(f)=0$ is derivable over $K$ in degree at most $4qw+2$.
The local property and \eqref{eq:transfer} give this for every retained
input word, since it reads at most $w$ blocks. Complement equations follow by adding the two complementary
outputs on the same tree and using its path sum. Linear combinations
preserve the assertion.

For a multiplier $h$ in \eqref{eq:closure} and $u\in D$,
Lemma~\ref{lem:compare} gives
\[
                 L(h)L(u)=L(\red(hu))
\]
as a derivable equality of degree at most $4qw+2$. Indeed the
concatenated and the reduced-word trees both have depth at most
$2qw$ and agree on every full answer table, even one with collisions.
In case of opposite requirements the product test is identically
zero. For $f\in U_K$ multiply the already derived line $L(f)$
by $L(h)$. Each of $L(f)$ and $L(h)$ has degree at most $qw$,
since a single literal reads just one block and $w\ge1$. Thus the
degree needed is at most
\[
 \max\{4qw+2,\ \deg L(f)+\deg L(h)\}\le 4qw+2,
\]
with the zero polynomial handled trivially. Now use the displayed
equalities term by term. If $hf\in V_K$, coefficients of every
outside word cancel before or after applying $L$, since the same
tree is used each time that word occurs. This proves the claim
at every native step.

\hl{Why the budget is independent of the number of exchanges}
A published word satisfies the left side of \eqref{eq:transfer}
in its sending field. The right side then gives a new derivation
in each receiving field by the first part of the proof. No
coefficients are transferred. This starts the same induction at
the next stage with the same degree bound. If the terminal space contained $1$, \eqref{eq:transfer}
would exclude the empty accepting path for $1$. Its pin is
extendible, a contradiction.
\end{proof}

The distinction between a polynomial and a derivable zero is
important here. A word with no extendible accepting path may still
give a nonempty sum of monomials. The Hall argument in
Lemma~\ref{lem:pin} supplies the required equations in every field.
\section{A sparse formula for all binary prefixes}\label{sec:prefix}

Take a source CNF $A$ of width at most three. Simplify repeated
literals and discard tautological clauses. Add a fresh forced bit
if the clause list is empty. Let $n$ be the maximum of the variable count,
the clause count and a fixed lower threshold. Pad to $n$ bits
with unused bits. Take the graph of Lemma~\ref{lem:graph} with
$m$ polynomial in $n$, $m/n$ tending to infinity and $m<2^n$.
We specify the polynomial in Section~\ref{sec:lift}.
Index the rows by $(j,b)$ for $1\le j\le m$, $b\in\bits$,
and the columns by $k\in\{1,\ldots,m\}$.

\subsection{Slots and clauses}

Build $\cnf(A)$ with layers $t=0,\ldots,n$ and $m$ slots per
layer. Each slot is one block of bits. Slot $(t,j)$ has an activity
bit $a$ and a history $h_1,\ldots,h_t$. Require activity at $(0,1)$
by a unit clause. The graph is the same at every transition.
For a slot at $t<n$ impose the following rules for each $b\in\bits$.
In the display primes refer to slot $(t+1,k)$.
\begin{align}
 &\neg a\ \vee\ \bigvee_{k\in N(j,b)} y_{bk}, \label{eq:select}\\
 & y_{bk}\ \Longrightarrow\ a',\qquad
   y_{bk}\ \Longrightarrow\ (h'_{t+1}=b), \label{eq:newbit}\\
 & y_{bk}\wedge(h_i=c)\ \Longrightarrow\ d_{bkic},\qquad
   d_{bkic}\ \Longrightarrow\ (h'_i=c)
   \quad(i\le t,\ c\in\bits). \label{eq:copy}
\end{align}
Here $N(j,b)$ is the neighbor set of row $(j,b)$.
The $y$ and $d$ bits belong to the parent block and are present only
for allowed $k$. We impose no uniqueness condition on the selections.
The intermediate $d$ bits make every clause meeting two blocks binary.

At a last-layer slot, require that if active it chooses at least one
clause of $A$, using one selector per source clause. Selection of a
clause implies falsity of each of its literals in the history.
These constraints are internal to the slot.

For each disjunction $\ell_1\vee\cdots\vee\ell_s$ with $s>3$
use a chain in the same block, with new bits $r_1,\ldots,r_{s-3}$,
\[
 \ell_1\vee\ell_2\vee r_1,\quad
 \neg r_i\vee\ell_{i+2}\vee r_{i+1}\ (1\le i\le s-4),\quad
 \neg r_{s-3}\vee\ell_{s-1}\vee\ell_s .
\]
Resolving the chain recovers the disjunction. When it holds, set
$r_i$ to one exactly when the first $i+1$ literals are all false.
These chain bits are ordinary data bits in Section~\ref{sec:lift}.

Each block has $O(n)$ bits and literal occurrences charged to it,
including outgoing implications. It meets at most $2\Delta$ child
blocks and at most $\Delta$ parent blocks. Thus the graph joining
blocks that share a clause has degree at most $3\Delta$ and the
total length is $O(mn^2)$. Every used history bit is written explicitly.

\begin{lemma}\label{lem:easy}
The formula $\cnf(A)$ is unsatisfiable. If $A$ is satisfiable,
there is a polynomial-size resolution refutation with weakening
in which each line meets at most two blocks.
\end{lemma}
\begin{proof}
In a satisfying assignment every length-$t$ binary string must be
the history of some active slot at layer $t$. This follows from
the root unit and \eqref{eq:select}--\eqref{eq:copy}, by extending
each active history with both bits. Distinct histories cannot
occupy the same slot. At the last layer $2^n>m$.

Now fix a satisfying assignment $x^*$ of $A$. At every slot derive
the clause
\begin{equation}\label{eq:mismatch}
        \neg a\ \vee\ \bigvee_{i\le t}(h_i\ne x_i^*).
\end{equation}
At a terminal slot every source clause has a literal true under
$x^*$. The corresponding implication gives the negated selection
bit disjoined with a history mismatch. Weaken to include all
mismatches and resolve through the terminal selection clause.

Working backwards, set $b=x^*_{t+1}$. For each allowed $k$,
resolve the child's clause \eqref{eq:mismatch} against
\eqref{eq:newbit}, replacing the inactivity and last mismatch
by $\neg y_{bk}$. For each old mismatch use the two clauses
in \eqref{eq:copy} with $c=x_i^*$ to replace the child mismatch
by the parent mismatch and $\neg y_{bk}$. Only the parent and
this child are used. Resolving the resulting clauses against
\eqref{eq:select} gives \eqref{eq:mismatch} at the parent.
All long disjunctions can first be recovered within one block.
The designated root and its unit finish the proof. Each child
clause can be reused, so the total cost is polynomial.
\end{proof}

\subsection{Answering a slot from local queries}

\begin{lemma}\label{lem:back}
If $A$ is unsatisfiable, the blocks of $\cnf(A)$ satisfy the local
property of Proposition~\ref{prop:block} with $q=\Delta n+2$.
Consequently every detecting dictionary has a word meeting
$\Omega(m/n)$ blocks.
\end{lemma}
\begin{proof}
Use the same row choices at all transitions. Each computation
reads the same complete table, including on revisits to a row. To find a predecessor
of slot $(t,k)$ when $t>0$, query every row adjacent to column $k$.
If no row chooses $k$, stop. Otherwise take the first such row
$(j,b)$ in a fixed order, record $b$, and continue from $(t-1,j)$.
This defines a tree on every full answer table. Under an injective
record the predecessor, when present, is unique.

Mark the slot active exactly when this walk reaches the designated
root. Reverse the recorded bits to obtain its history. For an
active nonterminal slot query both outgoing rows and select precisely
the two indicated successors, one for each $b$. Fill each $d$ with
the conjunction on the left of \eqref{eq:copy}. At an active
terminal slot select the first source clause falsified by the
history. Such a clause exists by the assumption on $A$. For an
inactive slot use a fixed dummy history, zero selections and zero
copying bits. Complete all disjunction chains by their prefix rule.
There are at most $\Delta t+2$ row queries before bypassing repeats.

Every internal clause holds on the resulting block. Consider a
parent and child with an injective joint record. If the parent
selects the child, the child's predecessor search includes the
selecting row and hence uniquely recovers it. Its remaining walk
retraces the parent's walk by determinism. The child is active with
exactly the parent's history followed by the prescribed new bit.
This verifies every crossing clause. An extendible record is
injective, as required. Finally take
$w=\lfloor R/(32\Delta q)\rfloor$. For sufficiently large $n$,
$R\ge 16\Delta+2$, so
\[
          4qw+2\le R/(8\Delta)+2
          \le \lfloor R/2\rfloor/(2\Delta).
\]
Since $R=\Theta(m)$, $q=\Theta(n)$ and $m/n\to\infty$,
the floor leaves $w=\Omega(m/n)$ and in particular $w\ge1$.
The required threshold depends on the graph constants.
\end{proof}

The two arguments use opposite properties of the source. A satisfying
assignment singles out one history whose exclusion can be propagated
backwards. When every history falsifies a clause, the terminal blocks
can instead be completed for every locally consistent walk.
\section{Width three and three occurrences}\label{sec:lift}

We turn the block lower bound into a cardinality lower bound using
one selector per slot, following de Rezende et al.~\cite{DGR}. The splitting variables must themselves be safe for use
in a dictionary. We describe the projection of these variables
explicitly.

\subsection{Transforming the clauses}

For each block $V$ introduce a bit $s_V$ and replace each data
bit $x$ there by two versions $x^{[0]},x^{[1]}$. For each clause $C$
and each choice of indices $i_V\in\bits$ for the blocks of $C$,
form the clause
\begin{equation}\label{eq:guard}
    C\bigl(x\mapsto x^{[i_V]}\text{ for }x\in V\bigr)
             \ \vee\ \bigvee_{V\text{ met by }C}(s_V\ne i_V).
\end{equation}
Negated literals keep their signs. The new width is at most four
since crossing clauses were binary. Split each four-literal clause
into two using a fresh private bit $z$
\begin{equation}\label{eq:split}
       A_1\vee A_2\vee z,\qquad \neg z\vee B_1\vee B_2 .
\end{equation}
For an internal clause order the four literals as $g,a,b,c$ with
selector guard $g$ first. For a crossing clause order them as
$g,a,g',b$ with each guard next to its own data literal.

Finally replace the occurrences of each bit by separate bits.
For $r\ge2$ occurrences add the $r$ implications along a directed
cycle of the new bits, a standard occurrence reduction~\cite{Tov}. A single occurrence
needs no implication.
Call the resulting formula $\lift(A)$. A bit occurs in one
two- or three-literal data clause and at most two binary cycle
clauses. It has at most two neighbors from the data clause and
two from its cycle, giving primal degree at most four. These operations
increase length by only a constant factor. A solution would make
all copies on a cycle equal. Resolving each split recovers its
guarded clause, and reading the selected data recovers a solution
of $\cnf(A)$. Lemma~\ref{lem:easy} rules this out.

\begin{lemma}\label{lem:guard}
For satisfiable $A$, $\lift(A)$ has a polynomial-size resolution
refutation.
\end{lemma}
\begin{proof}
Use the cycle implications to move occurrences to one chosen
representative per bit, following the directed path giving the
required implication for each sign. Resolve on each $z$ to recover
\eqref{eq:guard}.

For each line of Lemma~\ref{lem:easy} maintain all guarded versions
on its blocks. In an inference fix the indices on the union of
the participating blocks. Add any missing guards by weakening and
carry out the inference on the chosen data. Resolve the two guard
choices for each block no longer used in the conclusion. A constant
number of blocks is involved since each line uses at most two.
The final empty clause needs no guards.
\end{proof}

\subsection{A projection that also handles the splitting bits}

\begin{lemma}\label{lem:lift}
If a dictionary of size $M$ detects $\lift(A)$, some dictionary
detects $\cnf(A)$ with every word meeting at most $C\log(2+M)$
blocks. The constant depends only on the degree bound of the
block graph.
\end{lemma}
\begin{proof}
First identify the copies of each cycle. Independently at every
block choose the selector by a fair coin. Map each data bit of the
chosen version to its original bit, and each bit of the other
version to an independent fair constant. Extend each assignment
to its twin by the opposite value or opposite symbol. A guard is
zero when its version is selected.

For an internal split of $g\vee a\vee b\vee c$ use the following
image for $z$, writing $a,b,c$ also for their images. With $g=0$
take the opposite literal of $a$. With $g=1$ take
$\eta(b\vee c)$, where $\eta$ is an independent fair bit and
$b,c$ are constants. In the first case the first half is true
and the second is the original clause. In the second case both
halves are true.

\Needspace{10\baselineskip}
For a crossing split use the following table, with a fresh coin for each split.
\begin{center}
\begin{tabular}{@{}cccll@{}}
\toprule
$g$ & $g'$ & Image of $z$ & First half & Second half\\
\midrule
0&0&$\neg a$ & true & $a\vee b$\\
0&1&$1$      & true & true\\
1&0&$0$      & true & true\\
1&1&$\eta$   & true & true\\
\bottomrule
\end{tabular}
\end{center}
Here $\neg a$ denotes the formal opposite of the literal, so
the image remains a symbol. Every unsplit clause also becomes true
or an original clause. Cycle implications become tautologies.

\hl{Detection survives each outcome}
Write $\phi$ for the substitution. It preserves the defining
relations in $R_K$ since opposite symbols have opposite images.
Put $D'=\phi(D)\setminus\{0\}$ and, for an earlier public set $P$,
put $P'=\phi(P)\setminus\{0\}$. In particular $1\in D'$.
With the formulas indicated as superscripts, we claim that
\begin{equation}\label{eq:project}
 \phi\bigl(U_K^{\lift(A)}(D,P)\bigr)
           \subseteq U_K^{\cnf(A)}(D',P').
\end{equation}
A retained \emph{input} clause word maps to zero or a retained
original clause word, by the two split rules. A retained complement
maps to zero or a retained complement. A multiplier maps to zero,
one, a single symbol or an image word. If $hf$ passes the support
test, $\phi(h)\phi(f)=\phi(hf)$ lies in $\operatorname{span}_K D'$
even if some outside terms canceled. Induction on
\eqref{eq:closure} gives \eqref{eq:project}.

Published words need not map to input words. Instead induct on
batches. Each nonzero image can be published by the same field,
by \eqref{eq:project}. Its length has not increased. Zero images
can be omitted. A larger public set can only enlarge the next
spaces. At termination the image of $1$ is $1$, proving detection.

\hl{A simultaneous bound for the entire dictionary}
Associate a factor to the block of its bit, or to the two endpoint
blocks for a crossing split. Copies inherit these scopes.
Each signed factor maps to zero with probability at least $1/8$.
Selectors are fair. A data bit is unselected with probability
$1/2$ and then fair. For an internal split, the event $g=1$,
$\eta=1$, $b=1$ has probability $1/8$ and makes $z=1$.
The event $g=1$, $\eta=0$ makes $z=0$. For a crossing split
use the last row of the table and either value of $\eta$.

Let a word involve a union of scopes of size $u$. Take a maximal
pairwise disjoint collection of its factor scopes. Each selected
scope has at most two endpoints, and every omitted scope intersects
one selected scope. Since the block graph has maximum degree at
most $3\Delta$, the union is covered by the closed neighborhoods
of the selected endpoints. There are at least $u/(2+6\Delta)$
selected scopes. The individual zero events on them are independent.
Hence
\begin{equation}\label{eq:survive}
 \Pr[\text{the word survives}]
       \le (7/8)^{u/(2+6\Delta)} .
\end{equation}
Choose $C$ large enough that the sum of these bounds over the
at most $M$ words with $u>C\log(2+M)$ is less than one.
Some outcome kills all those words. Images of the others use only
original blocks in their scopes.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:gap}]
Fix an integer $k\ge1$ with $3/(2k+2)\le\varepsilon$ and take
$B_0=n^k$ in Lemma~\ref{lem:graph}. Thus $m=C_0 n^{2k}$.
Choose the constant lower threshold for padding so that $m<2^n$
and the preceding asymptotic bounds apply. The reduction, including
the graph, is deterministic and polynomial for fixed $k$. Its length
satisfies $mn\le N=O(mn^2)=O(n^{2k+2})$, since at least one
clause is written per nonterminal slot.

In the satisfiable case apply Lemma~\ref{lem:guard} and the
single-field simulation in Section~\ref{sec:model}. Otherwise
Lemmas~\ref{lem:back} and~\ref{lem:lift} imply, for every detecting
dictionary of size $M$,
\[
      \log(2+M)=\Omega(m/n)=\Omega(n^{2k-1})
          =\Omega\bigl(N^{(2k-1)/(2k+2)}\bigr).
\]
Since $(2k-1)/(2k+2)=1-3/(2k+2)$, this proves the claimed gap.
By Lemma~\ref{lem:criterion}, a flat or hybrid proof of size $s'$
would give $M\le 1+2s'$ for some such dictionary. The same
exponential lower bound follows for $s'$.
The random choices in Lemma~\ref{lem:lift} are used only to prove
the lower bound. They are never sampled by the reduction.
\end{proof}

\hl{Comparison with the general width bound}
It is useful to locate the gain from projecting the entire list.
Suppose $A$ is unsatisfiable and a flat or hybrid proof of
$\lift(A)$ on $v$ bits has size $s'$. The joint width result
of Li~\cite[Corollary~5.3]{LiW} gives a flat proof with private
degree and public width at most
$d'=O(1+\sqrt{v\log(2+s')})$, since the input width is three.
In the flat extraction in Lemma~\ref{lem:criterion}, the
monomial and its guard each have length at most $d'$, so every
word has length at most $2d'$. Any one projection in Lemma~\ref{lem:lift}
preserves detection and cannot increase length. Thus
Lemma~\ref{lem:back} forces $2d'=\Omega(m/n)$. Since $m/n\to\infty$ and $v=O(mn^2)$, the estimate obtained in
this way is
\[
        \log(2+s')=\Omega\!\left(\frac{(m/n)^2}{v}\right)
                    =\Omega(m/n^4).
\]
Taking $k$ larger would again give exponents arbitrarily close to
one. At the same $m,n$, the simultaneous projection gives the
stronger $\Omega(m/n)$ bound and applies directly to dictionaries.
The preceding proof of Theorem~\ref{thm:gap} does not use the
joint width result.

\section{The resulting search problems}\label{sec:search}

\begin{proof}[Proof of Theorem~\ref{thm:search}]
\hl{Decision}
Reject $t=0$ since every dictionary includes $1$. For $t>0$
a list of $t$ words has a polynomial-length encoding in $N+t$,
using one of three states per bit in each word. Repetitions are
allowed for padding. Lemma~\ref{lem:criterion} checks the list,
giving membership in $\NP$. For hardness fix one value of
$\varepsilon$, for instance $3/4$. The satisfiable case of
Theorem~\ref{thm:gap} has a fixed polynomial upper bound $p(N)$
on the dictionary size. Output the pair $(\lift(A),1^{p(N)})$,
taking the bound integer valued. In the other case the lower bound
exceeds $p(N)$ once $N$ is large enough. Since $N\ge mn$, increase
the fixed lower threshold on $n$ after preprocessing to cover
all source formulas. This reduces $3$-SAT to the decision problem.

\hl{From decision to candidates}
Under (i) test budgets $1,2,4,\ldots$ until success. The last
budget is at most twice the optimum. To find the witness, extend
a fixed-length encoding one bit at a time by asking whether a
witness with a given prefix exists. These questions are in $\NP$,
which proves (ii). Given (ii), stop the algorithm after its
polynomial time bound evaluated at $N+t+2$, outputting an empty
list on timeout. This proves (iii). For (iii) to (iv) use $t=N$.
Take the entire list of valid words, add $1$ and remove repetitions.
It detects whenever the promised sublist exists, by monotonicity.
This gives (iv) with $\alpha=1$.

\hl{Why a promise of very small dictionaries suffices}
Assume (iv). Append disjoint clauses $u_i\vee v_i$ on fresh pairs
of variables to $\lift(A)$. They preserve all the syntactic bounds
and leave the optimum unchanged. One can ignore them, and conversely
setting all their bits to one projects any detecting dictionary
to one for the unpadded formula by the homomorphism argument in
Lemma~\ref{lem:lift}. This projection also respects caps and schedules.

\Needspace{7\baselineskip}
Fix a positive integer $b$ with $b\alpha>\deg p$. Add $N^b$
such clauses. Each contributes two variables, one clause and
two occurrences. Hence $N'=N+5N^b$ and $(N')^\alpha\ge p(N)$
for sufficiently large $N$. Fix a nondecreasing polynomial clock
$T$ bounding the running time on promised inputs. On the hard
side the minimum list size exceeds $T(N')$ for sufficiently
large $N$, since $N'$ is polynomial in $N$. As before we can
increase the fixed threshold on $n$. Run the algorithm for
$T(N')$ steps. Accept only if it returns a list that passes
the polynomial-time test. This decides $3$-SAT and proves (i)
without using any guarantee outside the promise.

\hl{Proof search and communication rules}
Under (i), guess and verify an explicitly written proof using a
unary size bound and apply the same doubling and prefix procedure.
Indices, exponents and references have polynomial encoding length
in the input and size bound. The rules at a node, including the
sources of all premises, are checkable directly in polynomial
time. This gives (v) and (vi). Conversely, either search applied to
the gap can be stopped at its polynomial time bound for the easy
case, and a returned proof can be checked. In the hard case no
such short proof exists.

The upper bound uses just one terminal field. The lower bound
permits every field at every step with no width restriction.
Thus the decision and dictionary arguments apply unchanged to the
stated restricted communication rules. The direct conversion of hybrid proofs in Lemma~\ref{lem:criterion}
uses unrestricted exchange.
\end{proof}

\begin{proposition}[Small syntactic bounds]\label{prop:easy}
A polynomial-size detecting dictionary can be found in polynomial
time on contradictory formulas of width at most two or with at most
two occurrences of each bit, even with no public messages.
\end{proposition}
\begin{proof}
At width two, eliminate a bit by taking all nontautological
resolvents on it and discarding the clauses containing it.
Every assignment satisfying the remaining formula extends to the
eliminated bit. Two opposite demands would falsify a resolvent.
Width stays at most two and there are only quadratically many
distinct clauses. Recording the inferences gives a polynomial
refutation on contradictory inputs.

With at most two occurrences, apply unit propagation and record
the resolutions. If it stops without an empty clause, each of any
$h$ remaining clauses has at least two literals. At most two
incidences per bit imply at least $h$ distinct neighboring bits.
Hall's theorem assigns a distinct bit to each clause. Set each
assigned literal true, then restore the propagated values.
This contradicts unsatisfiability. Convert either derivation by
Section~\ref{sec:model}.
\end{proof}

These algorithms find some small dictionary. They make no claim
about computing the exact minimum. Also, if every clause contains
exactly three distinct bits and each bit occurs at most three times,
the same incidence argument always gives a satisfying assignment
\cite{Tov}. The binary clauses in Theorem~\ref{thm:gap} are essential
to its formulation. The results concern explicit lists on input
variables. They allow unrestricted clause width in the lower bound
but do not give a lower bound for lists represented by circuits or
for proofs with extension variables.
\clearpage
\phantomsection\addcontentsline{toc}{section}{Funding}
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\phantomsection\addcontentsline{toc}{section}{AI use declaration}
\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.
\phantomsection\addcontentsline{toc}{section}{References}
\begingroup
\small
\setlength{\bibsep}{3pt}

\endgroup
\end{document}